\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\usepackage{doi}
\usepackage{fancyhdr}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\title{An Explicit Lower Bound for the Proportion of\\
Isolated Zeros of the Riemann Zeta Function}
\author{Cheolmin Kim\\[3pt]
\small Independent Researcher, Republic of Korea}
\date{11 November 2026\\[4pt]
\small Preprint v0.4 --- not peer reviewed}
\hypersetup{pdftitle={An Explicit Lower Bound for the Proportion of Isolated Zeros of the Riemann Zeta Function},
pdfauthor={Cheolmin Kim},pdfsubject={Preprint v0.4; unconditional isolated-zero proportion}}
\begin{document}
\maketitle
\begin{abstract}
We study isolation in the full sequence of nontrivial zeros of the
Riemann zeta function with positive ordinate, counted with multiplicity.
For every fixed $0<c\le10^{-5}$, we prove unconditionally that the
lower limiting proportion of zeros whose two neighboring gaps both
exceed $2\pi c/\log X$ is at least $0.672468$.  Here $X$ is the common
height cutoff and the neighbors are taken from the infinite sequence.
This refines Lamzouri's small-fixed-gap bound $0.6552\ldots$.
We retain his isolation argument and the Montgomery--Taylor kernel,
while replacing the linear cost of horizontal displacement by a
certified majorant with a positive threshold.  Young's shifted
mollified second moment bounds the corresponding truncated
displacement moment.  We supply the boundary and global-height
arguments and obtain a gap loss $6\pi^2c^2$ uniform under the required
smoothing.  A fixed interval-arithmetic certificate completes the
numerical estimate.  The result is asymptotic and gives no effective
first height.
\end{abstract}
\section{Introduction and statement of the result}\label{sec:introduction}

How often is a zero of the Riemann zeta function separated from both
of its neighbors by a fixed positive fraction of the average spacing
$2\pi/\log X$?  This asks for more than simplicity on the critical
line: the two neighboring gaps are measured in the full sequence of
zeros, including zeros off the line and all multiplicities.

Let $\rho_n=\beta_n+i\gamma_n$ run through all nontrivial zeros of the
Riemann zeta function in the upper half-plane, with multiplicity, in
nondecreasing order of ordinate.  The sequence is infinite and is not
truncated when a height $X$ is chosen.  Put
\begin{equation}\label{eq:N-definition}
 N(X)=\#\{n:0<\gamma_n\le X\}.
\end{equation}
For $X>1$ and $c>0$, define
\begin{equation}\label{eq:B-definition}
\begin{split}
 B_0(X,c)=\#\bigg\{n\ge2:\;&0<\gamma_n\le X,\\[-2pt]
 &\min(\gamma_{n+1}-\gamma_n,\gamma_n-\gamma_{n-1})
       >\frac{2\pi c}{\log X}\bigg\}.
\end{split}
\end{equation}
A repeated ordinate creates a zero gap.  The upper neighbor of the
last zero counted by $N(X)$ is still taken from the infinite sequence, and the
condition $n\ge2$ excludes its first member.  These conventions ensure
that $B_0(X,c)$ tests isolation in the full array rather than in a
selected subset.  Every counted zero is simple and lies on the critical
line, since a zero off the critical line has a distinct reflection mate
$1-\overline\rho$ at the same ordinate.  Simplicity alone, however,
gives no control of the two neighboring gaps.

\subsection*{Background}
Pair correlation has long been used to obtain lower bounds for the
proportion of simple zeros.  Assuming the Riemann hypothesis,
Montgomery \cite{Montgomery1973} showed that at least two thirds of the
zeros are simple.  Montgomery and Taylor improved the proportion to
$\frac32-\frac1{\sqrt2}\cot(1/\sqrt2)=0.67250\ldots$ by optimizing the
test kernel \cite{Montgomery1975}; see also Cheer and Goldston
\cite[Section~2]{CheerGoldston1993} for an account of this method.
Baluyot, Goldston, Suriajaya and Turnage-Butterbaugh
\cite{BGSTB2024} subsequently established an unconditional version of
Montgomery's pair-correlation theorem.  The same numerical constant
was later obtained unconditionally for zeros that are simple and lie
on the critical line, by Alp\"oge and Furman
\cite[Theorem~A]{AlpogeFurman2026} and, by a different argument,
Lamzouri \cite[Theorem~1.1]{LamzouriSimple2026}.

Isolation is a stronger condition: a simple zero can still have an
arbitrarily close neighbor.  In 2024, Gonek and Sahay
\cite[Section~1]{GonekSahay2024} noted that no unconditional result was
known even for infinitely many pairs of consecutive gaps meeting the
threshold $2\pi c/\log T$ with a single fixed $c>0$.  Lamzouri
\cite[Theorem~1.1]{Lamzouri2026} answered this question with a positive
proportion: for the counting function \eqref{eq:B-definition}, he
proved the unconditional lower bound $0.6552\ldots$ for sufficiently
small fixed $c$, and $0.50875$ at $c=1/6$.  Ang\'on, Ross, Tang and
Zhao \cite[Theorem~1]{AngonRossTangZhao2026} also obtained lower
proportions for two, three and four consecutive gaps, including
$0.3450014\ldots$ for two consecutive gaps each at least
$2\pi c/\log X$, for every fixed $0<c\le1/4$.

The present note refines Lamzouri's small-gap bound.  The gap range in
the following theorem is much smaller than $c=1/6$.

\begin{theorem}\label{thm:main}
Without assuming the Riemann hypothesis, for every fixed
$0<c\le10^{-5}$,
\begin{equation}\label{eq:main}
 \liminf_{X\to\infty}\frac{B_0(X,c)}{N(X)}\ge0.672468.
\end{equation}
\end{theorem}

Here $c$ is fixed independently of $X$, and both inequalities in
\eqref{eq:B-definition} are strict.  The assertion is asymptotic;
the proof supplies no effective first height.  We use the same global
normalization $\log X$ for gaps and horizontal displacements.  The
bound is within $3.3\times10^{-5}$ of the constant $0.67250\ldots$
recalled above.

\subsection*{Method and contribution}
Lamzouri's isolation argument uses three ingredients.  A
finite-multiset projection inequality turns a pair-energy bound into a
lower bound for isolated zeros.  An unconditional complex
pair-correlation formula evaluates that energy using the
Montgomery--Taylor density.  A mollified second moment, together with
Littlewood's lemma, controls the off-critical-line zeros that enter
through a projection deficit.  We retain the projection framework and
the pair-energy constant.  The improvement in the small-gap proportion
comes from sharpening the bound for the off-line deficit.  In
\cite[Remark~1.2 and Section~3.3]{Lamzouri2026}, Lamzouri notes that
better mollifiers may reduce this cost.  We also make the finite-gap
loss uniform in the test density, allowing us to state an explicit
range of gap parameters.

For $\rho=\beta+i\gamma$ with $\beta>1/2$, put
$y=(\beta-1/2)\log X/(2\pi)$, and write $v_+=\max(v,0)$.
The isolation inequality involves the positive part of the deficit
$H_f(y)$ defined in \eqref{eq:transfer-defect}.  In place of a bound
$[H_f(y)]_+\le\alpha(f)y$, we use
$[H_f(y)]_+\le\ell(y-a)_+$ with $a=6/5$ and $\ell=663/1000$.
This majorant charges the positive deficit only for normalized
displacement beyond $a$.  Every zero remains in the counted array,
and the pair-energy term is retained.  The gap loss is controlled
separately and uniformly in the test density.

\Needspace{9\baselineskip}
A positive real shift in Young's mollified second moment
\cite[Lemma~3]{Young2010} gives the matching truncated moment:
\[
 \limsup_{X\to\infty}\frac1{N(X)}
 \sum_{\substack{0<\gamma\le X\\\beta>1/2}}(y-a)_+
 \le D_P(a,\theta)=\frac{\log m_P(2\pi a,\theta)}{4\pi}.
\]
The fixed inputs and the functions $m_P$, $D_P$ are specified in
\eqref{eq:fixed-parameters}--\eqref{eq:D-definition}.
Positive real shifts already lie in Young's complex-shift formula; the
same main term also occurs in Conrey's Gaussian formulation
\cite[\S5, Proposition, p.~11]{Conrey1989}.

The distinction between truncated and untruncated displacement is
quantitatively important.  Conrey's explicit untruncated estimate
\cite[Theorem~3]{ConreyBAMS1989} gives the constant $0.0806$ used by
Lamzouri.  The density estimate in
\cite[Theorem~2]{ConreyBAMS1989} has an unspecified implied constant
and by itself does not give an explicit truncated cost.  For the fixed
inputs below, $m_P\approx1.000618744$ and
$D_P\approx0.0000492228663$.  Thus the new penalty is
$\ell D_P\approx0.0000326347603$, compared with approximately
$0.0173$ in the earlier estimate, while the pair-energy constant is
unchanged.  The smaller off-line penalty provides the numerical gain
in the small-gap lower bound; stating the explicit range
$0<c\le10^{-5}$ also requires the uniform gap estimate.

\subsection*{Outline of the proof}
Section~\ref{sec:young-boundary} derives the truncated displacement
moment from Young's formula, controlling the horizontal edges in
Littlewood's lemma and keeping one normalization across dyadic blocks.
Section~\ref{sec:finite-transfer} reconstructs the finite-multiset
isolation inequality with an explicit, test-density-uniform gap loss
$6\pi^2c^2$.  Section~\ref{sec:pair-transfer} uses the unconditional
complex pair-correlation formula of Baluyot, Goldston, Suriajaya and
Turnage-Butterbaugh \cite[Lemma~5]{BGSTB2024} to supply the pair energy,
with all zero occurrences and off-line reflection pairs retained.

Section~\ref{sec:certificate} certifies the deficit majorant for the
Montgomery--Taylor density on a compact interval, controls its tail,
and preserves the bound under admissible smoothing.  In
Section~\ref{sec:completion}, the height limit is taken with each
smoothing fixed, before the smoothing is removed.  Uniformity of the
gap loss yields the explicit parameter $c=10^{-5}$; the original
$O_f(c^2)$ remainder gives only the separate existence statement in
Remark~\ref{rem:existential}.

\subsection*{The explicit inputs}
For the truncated moment, take
\begin{equation}\label{eq:fixed-parameters}
 \theta=\frac{49}{100},\qquad
 a=\frac65,\qquad r=2\pi a,\qquad \ell=\frac{663}{1000},
\end{equation}
let
\begin{equation}\label{eq:P-definition}
 P(x)=
 \frac{\displaystyle\sum_{j=0}^{5}
       \frac{(37/10)^{2j+1}x^{2j+1}}{(2j+1)!}}
      {\displaystyle\sum_{j=0}^{5}
       \frac{(37/10)^{2j+1}}{(2j+1)!}}.
\end{equation}
This is a degree-eleven polynomial with rational coefficients and
$P(0)=0$, $P(1)=1$.  Set
\begin{align}
 m_P(r,\theta)
 &=1+\frac{1-e^{-2r}}{2r\theta}
       \int_0^1\bigl(P'(u)-\theta rP(u)\bigr)^2\,du,
       \label{eq:moment-cost}\\
 D_P(a,\theta)&=\frac{\log m_P(2\pi a,\theta)}{4\pi}.
       \label{eq:D-definition}
\end{align}
For the Montgomery--Taylor density \cite{Montgomery1975}, used in
\cite[\S3]{Lamzouri2026},
\begin{equation}\label{eq:MT-density}
 f_0(x)=\frac{\cos(\sqrt2\,x)}{\sqrt2\sin(1/\sqrt2)}
       \quad (|x|\le1/2),\qquad f_0(x)=0\quad (|x|>1/2),
\end{equation}
write
\begin{equation}\label{eq:MT-cost}
 C_{\mathrm{MT}}=\frac12+\frac{1}{\sqrt2}\cot(1/\sqrt2).
\end{equation}
The proof establishes the more informative bound
\begin{equation}\label{eq:quantitative-bound}
 \liminf_{X\to\infty}\frac{B_0(X,c)}{N(X)}
 \ge 2-C_{\mathrm{MT}}-\ell D_P(a,\theta)-6\pi^2c^2
 \qquad \left(0<c\le\frac1{4\pi}\right).
\end{equation}
Only the smaller range $c\le10^{-5}$ is asserted to yield the numerical
constant in Theorem~\ref{thm:main}.  A finite interval-arithmetic
certificate for the prescribed inputs gives
\[
 2-C_{\mathrm{MT}}-\ell D_P(a,\theta)-6\pi^2\,10^{-10}
       >0.67246806299>0.672468.
\]
Within this pair-energy method, $2-C_{\mathrm{MT}}$ is the value
reached when the off-line and gap costs vanish.

\subsection*{Comparison with other counting results}
Knausg{\aa}rd \cite[Theorem~1.3]{Knausgard2026} gives the
computer-assisted lower bound $1669159/2478195=0.673538\ldots$ for
zeros that are simple and lie on the critical line.  The simple-zero
results of Alp\"oge--Furman, Lamzouri
\cite{LamzouriSimple2026}, and Knausg{\aa}rd do not require a positive
lower bound on both neighboring gaps in the full zero array.  By
contrast, the two-gap result of Ang\'on, Ross, Tang and Zhao
\cite[Theorem~1]{AngonRossTangZhao2026} concerns consecutive gaps and
thus directly relates to two-neighbor isolation, up to endpoint
conventions; it uses non-strict inequalities and a much larger gap
range.  Theorem~\ref{thm:main} improves the lower proportion in its much
smaller fixed-gap range.

\subsection*{Conventions}
All sums over zeta zeros include multiplicity unless they are
explicitly over distinct support points or distinct conjugate pairs.
We use the standard analyticity and functional equation of $\zeta$,
its absolutely convergent Dirichlet series in $\Re s>1$, polynomial
growth on fixed vertical strips, Jensen's formula, and
\[
 N(X)=\frac{X}{2\pi}\log\frac{X}{2\pi}
       -\frac{X}{2\pi}+O(\log X).
\]
All asymptotic statements involving a test function are for that
function fixed before the height tends to infinity.
\section{A shifted moment and a global displacement bound}
\label{sec:young-boundary}

We derive the truncated displacement estimate used in the isolation
bound.  Young's formula first controls the mollified zeta function on
a short horizontal shift of the critical line.  Jensen's inequality
and Littlewood's lemma convert that mean square into a sum of zero
displacements; the last step expresses every displacement using
the same final height $X$.

Throughout this section $P$ is any fixed real polynomial with
$P(0)=0$ and $P(1)=1$, and $0<\theta<1/2$ is fixed.  We specialize
to \eqref{eq:fixed-parameters}--\eqref{eq:P-definition} only in the
numerical application.  All estimates in this section are unconditional.

\subsection{The external shifted-moment formula}

For $U>1$, put $L_U=\log U$, $M=U^\theta$, and
\begin{equation}\label{eq:young-A}
 A_U(t)=\sum_{n\le M}\frac{\mu(n)}{n^{1/2+it}}
       P\!\left(\frac{\log(M/n)}{\log M}\right).
\end{equation}
Here and below a sum with $n\le M$ is over positive integers, whether
or not $M$ is an integer.

\Needspace{14\baselineskip}
\begin{theorem}[Young's shifted-moment input]\label{thm:young-input}
Let $w_U$ be a real smooth function satisfying
\[
 0\le w_U\le1,\qquad \operatorname{supp}w_U\subset[U/4,2U],
 \qquad w_U^{(j)}(t)\ll_j (U/\log U)^{-j}\quad(j\ge0).
\]
For every fixed $R>0$, uniformly for complex
$|\alpha|,|\beta|\le R/\log U$,
\begin{align}
 &\int_{\R}w_U(t)\zeta(1/2+\alpha+it)
          \zeta(1/2+\beta-it)|A_U(t)|^2\,dt \notag\\
 &\hspace{25mm}
 =c_U(\alpha,\beta)\int_{\R}w_U(t)\,dt
      +O_{P,\theta,R,w}(U/\log U),\label{eq:young-shifted-input}
\end{align}
where
\begin{equation}\label{eq:young-main-external}
\begin{split}
 c_U(\alpha,\beta)=1+\frac1\theta
 \left.\frac{\partial^2}{\partial x\,\partial y}
 \left\{M^{-\beta x-\alpha y}
 \int_0^1\!\int_0^1
 U^{-v(\alpha+\beta)}P(x+u)P(y+u)\,du\,dv\right\}
 \right|_{x=y=0}.
\end{split}
\end{equation}
The dependence on $w$ is through fixed bounds for its scaled
derivatives; it is uniform over a family satisfying those bounds.
\end{theorem}

This is \cite[Lemma~3, equations (3.1)--(3.3)]{Young2010}, with $T$
renamed $U$.  Young's mollifier, evaluated on his reference line,
is exactly \eqref{eq:young-A}; its value there is independent of the
auxiliary reference-line shift.  The complex-shift statement permits
positive real $\alpha$ and $\beta$ directly.  Although an intermediate
formula in \cite[Lemma~6]{Young2010} first assumes
$|\alpha+\beta|\gg1/\log U$, the proof removes that restriction by
analyticity and the maximum-modulus principle; the displayed
Lemma~3 has no such restriction.  We use that lemma, including its
uniformity, as an external analytic theorem.

For $0\le\delta\le R/\log U$, define
\begin{equation}\label{eq:shifted-F}
\begin{split}
 \sigma&=\frac12+\delta,\qquad r_U=\delta\log U,\\
 \psi_{U,\delta}(s)
   &=\sum_{n\le M}\mu(n)n^{-s+\delta}
      P\!\left(1-\frac{\log n}{\log M}\right),\qquad
 F_{U,\delta}(s)=\zeta(s)\psi_{U,\delta}(s).
\end{split}
\end{equation}
In particular $\psi_{U,\delta}(\sigma+it)=A_U(t)$.  On putting
$\alpha=\beta=\delta$ in \eqref{eq:young-main-external}, the factor
depending on $x,y$ is $e^{-\theta r_U(x+y)}$.  Differentiating the
polynomial product therefore gives
\[
 \left.\partial_x\partial_y
 \{e^{-\theta r_U(x+y)}P(x+u)P(y+u)\}\right|_{x=y=0}
       =\bigl(P'(u)-\theta r_UP(u)\bigr)^2.
\]
Integration in $v$ now proves
\begin{equation}\label{eq:young-positive-moment}
 \int_{\R}w_U(t)|F_{U,\delta}(\sigma+it)|^2\,dt
 =m_P(r_U,\theta)\int_{\R}w_U(t)\,dt+O(U/\log U).
\end{equation}
The function $m_P$ is given by \eqref{eq:moment-cost}, with the
continuous value
\[
 m_P(0,\theta)=1+\frac1\theta\int_0^1P'(u)^2\,du.
\]
It is smooth for $r_U\ge0$, is at least $1$, and is bounded together
with its first derivative on each fixed compact interval.  Thus
$\log m_P$ is Lipschitz on such an interval.

For comparison with the earlier formulation in
\cite[\S5, Proposition, p.~11]{Conrey1989}, first take $r_U>0$
and set $t=\theta r_U$.  The same main term can be written as
\begin{equation}\label{eq:conrey-young-algebra}
 \frac{\displaystyle\int_0^1(P'+tP)^2\,du
       -e^{-2r_U}\displaystyle\int_0^1(P'-tP)^2\,du}{2t}
 =1+\frac{1-e^{-2r_U}}{2t}\int_0^1(P'-tP)^2\,du.
\end{equation}
Indeed, $2\int_0^1PP'\,du=P(1)^2-P(0)^2=1$, so the difference
between the two integrals without the exponential factor is $2t$.
Thus \eqref{eq:conrey-young-algebra} identifies the two forms of the
existing main term, with the sign and normalization of the positive
shift made explicit.  Both sides extend continuously to $r_U=0$.

\subsection{From a smooth moment to an unweighted logarithmic integral}

Littlewood's lemma uses an unweighted integral of $\log|F|$ on a
vertical segment.  A smooth plateau first bounds the mean square on
that segment, and Jensen's inequality then supplies the logarithmic
integral with the required constant.

\begin{lemma}[Plateau and Jensen]\label{lem:plateau-jensen}
For the function in \eqref{eq:shifted-F}, uniformly for
$0\le r_U\le R$,
\begin{align}
 \int_{U/2}^{U}|F_{U,\delta}(\sigma+it)|^2\,dt
 &\le\frac U2m_P(r_U,\theta)+O(U/\log U),
       \label{eq:unweighted-square}\\
 \int_{U/2}^{U}\log|F_{U,\delta}(\sigma+it)|\,dt
 &\le\frac U4\log m_P(r_U,\theta)+O(U/\log U).
       \label{eq:unweighted-log}
\end{align}
The logarithmic integral is a locally integrable improper integral
when the vertical segment contains zeros.
\end{lemma}

\begin{proof}
Choose a fixed smooth function $\chi$ with $0\le\chi\le1$,
$\chi(v)=0$ for $v\le0$, and $\chi(v)=1$ for $v\ge1$.
For $\Delta=U/\log U$, take
\[
 w_U(t)=\chi\!\left(\frac{t-U/2+\Delta}{\Delta}\right)
        \chi\!\left(\frac{U+\Delta-t}{\Delta}\right).
\]
Then $w_U=1$ on $[U/2,U]$, its support is contained in
$[U/2-\Delta,U+\Delta]\subset[U/4,2U]$ for large $U$, and
$\int w_U=U/2+O(\Delta)$.  All scaled derivative bounds are fixed.
Enlarging a nonnegative integral and applying
\eqref{eq:young-positive-moment} proves
\eqref{eq:unweighted-square}.

The function $F_{U,\delta}$ is analytic near this high vertical
segment and is not identically zero.  A zero of order $k$ contributes
$k\log|t-t_0|$ plus a bounded function locally, so its logarithm is
integrable.  Jensen's inequality for the concave logarithm, applied
to $|F|^2$ on an interval of length $U/2$, gives
\[
 \int_{U/2}^{U}\log|F(\sigma+it)|\,dt
 \le\frac U4\log\!\left(\frac2U
              \int_{U/2}^{U}|F(\sigma+it)|^2\,dt\right).
\]
The same inequality follows by first replacing $|F|^2$ by
$|F|^2+\varepsilon$ and passing to the limit.
Since $m_P\ge1$ and is bounded on $[0,R]$, the logarithm of the
error in \eqref{eq:unweighted-square} is $O(1/\log U)$.
This proves \eqref{eq:unweighted-log}.  The factor $U/4$ includes
both the interval length and $\log|F|=\tfrac12\log|F|^2$.
\end{proof}

\subsection{Horizontal arguments of the mollified zeta function}

The horizontal edges in Littlewood's identity require a bound on a
continuous argument of $F$.  The following lemma obtains it from
Jensen's formula and also counts the mollifier zeros needed when a
rectangle boundary is moved past a zero ordinate.

\begin{lemma}[Uniform horizontal-boundary bound]
\label{lem:horizontal-argument}
Keep $P,\theta,R$ fixed and let $F=F_{U,\delta}$ be as in
\eqref{eq:shifted-F}.  For sufficiently large $U$,
\begin{equation}\label{eq:right-edge}
 F(2+it)=1+O_{P,\theta,R}(1/\log U)
 \quad\hbox{uniformly for real }t.
\end{equation}
Suppose $U/3\le t\le3U/2$ and $2/5\le b\le\sigma$.  If
$F$ has no zero on $[b,2]+it$, continue its argument from the
principal value at $2+it$ along that segment.  Then
\begin{equation}\label{eq:horizontal-arg-bound}
 \sup_{b\le x\le2}|\arg F(x+it)|\ll_{P,\theta,R}\log U.
\end{equation}
The constant does not depend on the distance of $t$ from an
ordinate of a zero.  Moreover, every box
\[
 \sigma\le\Re s\le2,\qquad |\Im s-t_0|\le1,
 \qquad U/3\le t_0\le3U/2,
\]
contains $O_{P,\theta,R}(\log U)$ zeros of $F$, with multiplicity.
\end{lemma}

\begin{proof}
Write $B=\max_{[0,1]}|P|$ and $D=\max_{[0,1]}|P'|$.
For $n\le M$ we have $\delta\log n\le R\theta$ and
\begin{align*}
 \left|n^\delta P\!\left(1-\frac{\log n}{\log M}\right)-1\right|
 &\le B|n^\delta-1|
       +\left|P\!\left(1-\frac{\log n}{\log M}\right)-P(1)\right|\\
 &\le\left(BRe^{R\theta}+\frac D\theta\right)
                    \frac{\log n}{\log U}.
\end{align*}
Comparison with the absolutely convergent Dirichlet series for
$1/\zeta(2+it)$ gives
\[
 \left|\psi_{U,\delta}(2+it)-\frac1{\zeta(2+it)}\right|
 \ll\frac1{\log U}\sum_{n\ge1}\frac{\log n}{n^2}
                +\sum_{n>M}\frac1{n^2}
 \ll\frac1{\log U}.
\]
The bound $|\zeta(2+it)|\le\zeta(2)$ proves
\eqref{eq:right-edge}.  In particular, for large $U$,
$\Re F(2+it)\ge3/4$, the principal logarithm is continuous along
the whole right edge, and $|\log F(2+it)|\ll1/\log U$.

We next give a growth bound on the disks needed for Jensen's formula.
For $|z-2|\le3$ and the indicated heights $t$, the numbers $z\pm it$
have real part in $[-1,5]$ and imaginary part of size comparable to
$U$.  They stay away from the sole pole of $\zeta$.
Euler--Maclaurin summation, truncated at $N=\lceil U\rceil$ and
with the fourth-order Bernoulli remainder, gives uniformly in this
strip
\[
 |\zeta(s)|\ll U^2.
\]
For completeness, the finite sum is $O(U^2)$, the integral and the
finitely many correction terms are bounded by the same quantity,
and the remainder is bounded by a constant times
\[
 |s(s+1)(s+2)(s+3)|
       \frac{N^{-\Re s-3}}{\Re s+3}
       \ll U^{1-\Re s}\ll U^2.
\]
Also, for $\Re s\ge-1$,
\[
 |\psi_{U,\delta}(s)|
 \le B e^{R\theta}\sum_{n\le M}n
 \ll U^{2\theta}.
\]
Consequently
\begin{equation}\label{eq:F-polynomial-growth}
 \sup_{|z-2|\le3}|F(z\pm it)|\ll U^{2+2\theta}\ll U^3.
\end{equation}
This estimate uses no information about the location of zeta zeros.

Define the analytic function
\[
 G_t(z)=\frac12\left(F(z+it)+\overline{F(\overline z+it)}\right).
\]
The conjugated expression is analytic in $z$; since the coefficients
are real it also equals $F(z-it)$.  We have
$G_t(2)=\Re F(2+it)\ge3/4$ and $|G_t(z)|\ll U^3$ on the
radius-three disk.  If $n_t(2)$ is the number of zeros of $G_t$ in
$|z-2|\le2$, counted with multiplicity, Jensen's formula yields
\[
 n_t(2)\log(3/2)
 \le\log\sup_{|z-2|=3}|G_t(z)|-\log|G_t(2)|
 \ll\log U.
\]
Zeros on a circular boundary can be handled by a limiting radius.
On the real interval, $G_t(x)=\Re F(x+it)$, and $[b,2]$ lies
strictly inside the radius-two disk.  Hence the real part has
$O(\log U)$ zeros there.

Let $A(x)$ be the specified continuous argument.  Between consecutive
zeros of $\Re F(x+it)$ it lies in an open argument interval of length
$\pi$, because $F$ stays in one of the two open half-planes.  At a
zero of the real part the value of $F$ is nonzero by hypothesis,
so continuity permits only the same or an adjacent such interval.
If the real part has $n$ zeros, this proves
\[
 |A(x)|\le|A(2)|+(n+1)\pi.
\]
The right-edge estimate and the zero count prove
\eqref{eq:horizontal-arg-bound}.  This is a bound on the absolute
size of a continuously chosen argument; no bound on its total
variation is asserted or required.

Finally apply Jensen's formula to $F$ itself, centered at $2+it_0$,
using \eqref{eq:right-edge} and \eqref{eq:F-polynomial-growth}.
It has $O(\log U)$ zeros in the radius-two disk.  The box in the
statement is inside that disk, since its maximum distance from the
center is at most $\sqrt{(3/2)^2+1}<2$ for large $U$.
This counts zeros of the mollifier as well as zeros of $\zeta$;
no zeta zero-counting estimate has been applied to the mollifier.
\end{proof}

\subsection{Littlewood's identity and the four edges}

We now combine the logarithmic integral with the boundary estimates.
Keeping the mollified function fixed while taking limits of the
rectangle edges is essential: the auxiliary left edge may move,
but the shift defining the mollifier must stay unchanged.

\begin{lemma}[Block displacement estimate]\label{lem:block-displacement}
Uniformly for $0\le r_U\le R$, with
$\sigma=1/2+r_U/\log U$,
\begin{equation}\label{eq:block-displacement}
 \sum_{U/2<\gamma\le U}(\beta-\sigma)_+
 \le\frac{U}{8\pi}\log m_P(r_U,\theta)+O_{P,\theta,R}(U/\log U).
\end{equation}
The sum is over nontrivial zeta zeros, with multiplicity.
\end{lemma}

\begin{proof}
Fix $U,\delta$ and the analytic function $F=F_{U,\delta}$.
First take a rectangle $[b,2]\times[t_1,t_2]$ without boundary zeros,
where $b$ is near $\sigma$ and $t_1,t_2$ are near $U/2,U$.
There is no pole in this rectangle.  With the horizontal arguments
continued from the principal argument on the right edge,
Littlewood's identity is
\begin{equation}\label{eq:littlewood-four-edges}
\begin{split}
 2\pi\sum_{\rho_F\text{ in the rectangle}}
        m_{\rho_F}(\Re\rho_F-b)
 ={}&\int_{t_1}^{t_2}\log|F(b+it)|\,dt
     -\int_{t_1}^{t_2}\log|F(2+it)|\,dt\\
    &+\int_b^2\arg F(x+it_2)\,dx
     -\int_b^2\arg F(x+it_1)\,dx.
\end{split}
\end{equation}
Here $\rho_F$ ranges over distinct zeros and $m_{\rho_F}$ denotes
their order.

To verify the signs and the choice of argument, set
$u=\log|F|$ and $\phi(x,t)=x-b$.  In the distributional sense,
$\Delta u=2\pi\sum m_{\rho_F}\delta_{\rho_F}$.
Green's identity with $\phi$ gives the left and right logarithmic
integrals in \eqref{eq:littlewood-four-edges}.  The remaining right
edge term is
$(2-b)[\arg F(2+it_2)-\arg F(2+it_1)]$.
On the top and bottom edges, use $u_t=-v_x$ for a local analytic
logarithm $u+iv$ and integrate by parts.  Their endpoint terms cancel
that right edge term, leaving the displayed top integral minus the
bottom integral.  This argument uses local logarithms along the
edges and the distributional zero masses, so it does not presuppose
a logarithm on the interior containing zeros.

The horizontal integrals in \eqref{eq:littlewood-four-edges} are
$O(\log U)$ by Lemma~\ref{lem:horizontal-argument}.  The right
logarithmic integral is $O(U/\log U)$ by \eqref{eq:right-edge}.
Boundary zeros cause no additional term: keep $F$ fixed, choose
zero-free $b<\sigma$ approaching $\sigma$, and choose zero-free
heights approaching $U/2$ from below and $U$ from above.  The
horizontal bound is uniform in these choices.  Local factorization
at a zero implies convergence of the logarithmic integrals on the
vertical edges; a zero on $\Re s=\sigma$ has limiting weight zero.
The local zero count in Lemma~\ref{lem:horizontal-argument}, or
simply local discreteness followed by a limit, justifies the height
choice for $F$, including its mollifier zeros.  We obtain the
identity with limiting boundaries and the same error bounds.
Crucially, changing the auxiliary boundary $b$ in this limiting
argument does not change $\delta$ or the mollifier.

All zero weights on the left of \eqref{eq:littlewood-four-edges}
are nonnegative.  A common zero of $\zeta$ and $\psi$ has order equal
to the sum of their orders in $F$.  We may therefore discard all
mollifier zero contributions and retain the zeta zeros.  Applying
\eqref{eq:unweighted-log} to the remaining left integral gives
\[
 2\pi\sum_{U/2\le\gamma\le U}(\beta-\sigma)_+
 \le\frac U4\log m_P(r_U,\theta)+O(U/\log U).
\]
Discarding any contribution at the lower endpoint proves the
half-open version \eqref{eq:block-displacement}.
\end{proof}

\subsection{One normalization at the final height}

For a zero $\rho=\beta+i\gamma$ and final height $X$, write
\begin{equation}\label{eq:global-horizontal-y}
 y_{\rho,X}=\frac{\log X}{2\pi}(\beta-1/2).
\end{equation}
This definition uses the same height $X$ for every zero in the sum.
To retain this normalization when summing dyadic blocks, we keep the
vertical line fixed and allow the local shift parameter in Young's
formula to change from block to block.

\begin{proposition}[Global truncated displacement moment]
\label{prop:truncated-moment}
For every fixed $a>0$, fixed $0<\theta<1/2$, and fixed real polynomial
$P$ as above,
\begin{equation}\label{eq:global-truncated-moment}
 \limsup_{X\to\infty}\frac1{N(X)}
 \sum_{\substack{0<\gamma\le X\\\beta>1/2}}
       (y_{\rho,X}-a)_+
 \le D_P(a,\theta)
       =\frac{\log m_P(2\pi a,\theta)}{4\pi}.
\end{equation}
\end{proposition}

\begin{proof}
Put $L=\log X$, $r=2\pi a$, and fix throughout the argument the line
\[
 \sigma_X=\frac12+\frac rL.
\]
Take
\[
 J=\left\lfloor\frac{\sqrt L}{\log2}\right\rfloor,
 \qquad U_j=\frac X{2^j}\quad(0\le j<J).
\]
On the block $(U_j/2,U_j]$, use a mollifier of length $U_j^\theta$,
but keep its parameter $\delta=r/L$ fixed.  Thus the local shift
in Young's formula is
\[
 r_j=\delta\log U_j=r\frac{\log U_j}{L}
       =r+O_r(L^{-1/2}),
\]
whereas the vertical line is always $\sigma_X$.
All $r_j$ lie in a fixed compact interval for large $X$, so every
error constant in Lemma~\ref{lem:block-displacement} is uniform.
Since
\[
 \sum_{j<J}U_j=2X(1-2^{-J}),\qquad
 \sum_{j<J}\frac{U_j}{\log U_j}\ll\frac XL,
\]
and $\log m_P$ is Lipschitz on that compact interval, summing the
block estimate gives
\begin{equation}\label{eq:global-unnormalized}
 \sum_{X/2^J<\gamma\le X}(\beta-\sigma_X)_+
 \le\frac X{4\pi}\log m_P(r,\theta)+O(X/\sqrt L).
\end{equation}
The half-open blocks are disjoint even when their endpoints are
zero ordinates.  If kept separately, their horizontal-boundary
cost is only $O(J\log X)=O(L^{3/2})$, which is negligible here.

The relation between the two normalizations is exact:
\[
 (y_{\rho,X}-a)_+=\frac L{2\pi}(\beta-\sigma_X)_+.
\]
For the omitted low zeros, $0<\beta<1$ implies
$(y_{\rho,X}-a)_+\le L/(4\pi)$.  The Riemann--von Mangoldt formula
and $2^{-J}=O(e^{-\sqrt L})$ therefore give
\[
 \frac1{N(X)}\sum_{0<\gamma\le X/2^J}(y_{\rho,X}-a)_+
 \le\frac L{4\pi}\frac{N(X/2^J)}{N(X)}
 \ll L e^{-\sqrt L}=o(1).
\]
Multiply \eqref{eq:global-unnormalized} by $L/(2\pi N(X))$ and
use $N(X)\sim XL/(2\pi)$.  This proves
\eqref{eq:global-truncated-moment}.  Terms with $\beta\le1/2$ vanish,
so their omission from the displayed sum makes no difference.
\end{proof}

\begin{remark}\label{rem:global-order-limits}
The line $\sigma_X$ has not been replaced by $1/2+r/\log U_j$ on
individual blocks.  Such a replacement would change the truncated
quantity being bounded.  The proposition has fixed $P,\theta,a$
and involves no moving gap or smoothing parameter.  Its use of
asymptotic mean values gives a limiting inequality, without an
effective first height for a finite-height numerical assertion.
\end{remark}
\section{A uniform finite-multiset isolation inequality}\label{sec:finite-transfer}

The finite argument turns an upper bound for pair energy into a lower
bound for isolated points.  It groups nearby real points and treats
nonreal conjugate pairs through a projection deficit, following
\cite[Sections~2.1 and~2.3, especially (2.28) and (2.35)--(2.37)]{Lamzouri2026}.
We retain this construction and track the gap error uniformly in the
test density.  That uniformity will allow us to prescribe $c=10^{-5}$
before choosing a smoothing.

Put $I=[-1/2,1/2]$.  Let $\eta\in L^2(I)$ be real and even, with
$\int_I\eta(u)^2\,du=1$, and write $f=\eta^2$.  Extend both functions
by zero outside $I$.  Define the entire function and its real Laplace
restriction by
\begin{equation}\label{eq:kernel-and-Laplace}
 K_f(z)=\int_I f(u)e^{-2\pi iuz}\,du,
 \qquad M_f(y)=K_f(iy)=\int_I f(u)\cosh(2\pi yu)\,du.
\end{equation}
Thus $K_f$ is even, $K_f(0)=1$, and $M_f(y)\ge1$ for real $y$.
The defect function is
\begin{equation}\label{eq:transfer-defect}
 H_f(y)=1-\frac{4M_f(y)^2}{1+M_f(2y)}.
\end{equation}
It is even and satisfies $H_f(y)\le1$.

A finite multiset $Z\subset\C$ is called conjugation invariant when
$z$ and $\overline z$ have the same multiplicity.  Write $N=|Z|$ for
its cardinality with multiplicity.  Let $\operatorname{Iso}_c(Z)$ be
the number of its occurrences whose real part has distance greater
than $c$ from the real part of every other occurrence.  Such an
occurrence must be a simple real point: a repeated point or a nonreal
conjugate pair has two occurrences with the same real part.  Finally,
set
\begin{equation}\label{eq:finite-pair-energy}
 \mathcal S_f(Z)=\sum_{z,w\in Z}K_f(z-w)^2,
\end{equation}
where both sums count multiplicities.  The square in this formula is
an ordinary complex square.  Nonnegativity is asserted for the
whole sum, rather than for each summand.

\begin{proposition}[Uniform finite-multiset inequality]\label{prop:finite-isolation}
Let $Z$ be conjugation invariant, and let $z_1,\ldots,z_q$ contain one
representative of each distinct nonreal conjugate pair, with
$\Im z_j>0$.  For every $0<c\le1/(4\pi)$,
\begin{equation}\label{eq:uniform-finite-isolation}
 \operatorname{Iso}_c(Z)\ge
 2N-\mathcal S_f(Z)-\sum_{j=1}^q[H_f(\Im z_j)]_+
       -6\pi^2c^2N.
\end{equation}
The sum over conjugate pairs is without multiplicity.  The constant
$6\pi^2$ is independent of $f$ and $Z$ under the stated hypotheses.
\end{proposition}

\begin{proof}
All Hilbert-space inner products below are linear in the first
argument.  In $\mathcal H=L^2(I)$ put
\[
 \phi_z(u)=\eta(u)e^{-2\pi iuz},\qquad
 g_z=\frac{\phi_z+\phi_{\overline z}}2,\qquad
 h_z=\frac{\phi_z-\phi_{\overline z}}{2i}.
\]
Direct integration gives
\begin{equation}\label{eq:phi-inner-products}
 \langle\phi_z,\phi_w\rangle=K_f(z-\overline w),\qquad
 \|\phi_x\|^2=1\quad(x\in\R),\qquad
 \|g_z\|^2-\|h_z\|^2=1.
\end{equation}
In $L^2(I^2)$ define the ordinary tensor sum
$F=\sum_{z\in Z}\phi_z\otimes\phi_z$.  Conjugation invariance and
\eqref{eq:phi-inner-products} imply
\begin{equation}\label{eq:energy-as-norm}
 \|F\|^2
 =\sum_{z,w\in Z}K_f(z-\overline w)^2
 =\mathcal S_f(Z)\ge0.
\end{equation}
The norm identity explains why \eqref{eq:finite-pair-energy} uses
complex squares: its positivity holds after summing the full
conjugation-invariant multiset.

Let $R_1$ be the set of simple real points of $Z$, and let $R_2$ be
the set of distinct repeated real points, with $r=|R_2|$ and
multiplicities $m_x\ge2$.  Denote the multiplicity of each of
$z_j,\overline z_j$ by $m_j\ge1$.  Then
\begin{equation}\label{eq:F-decomposition}
 F=\sum_{x\in R_1}\phi_x\otimes\phi_x
   +\sum_{x\in R_2}m_x\phi_x\otimes\phi_x
   +2\sum_{j=1}^q m_j(g_{z_j}\otimes g_{z_j}-h_{z_j}\otimes h_{z_j}).
\end{equation}

First separate the simple real points by their distance from other
simple real points.  Let
\[
 \mathcal I=\{x\in R_1:|x-x'|>2c\text{ for all }x'\in R_1\setminus\{x\}\},
 \qquad d=|\mathcal I|.
\]
Order the remaining points on the real line and split them into
maximal consecutive clusters in which successive gaps are at most
$2c$.  Each cluster has at least two points.  A cluster of even size
is partitioned into consecutive pairs; a cluster of odd size is
partitioned into one consecutive triple and consecutive pairs.
Let $G_1,\ldots,G_A$ be the pairs and $T_1,\ldots,T_B$ the triples.
The two points in a pair differ by at most $2c$; in a triple each
successive gap is at most $2c$ and the extreme gap is at most $4c$.
In particular,
\begin{equation}\label{eq:group-cardinalities}
 |R_1|=d+2A+3B,\qquad
 N=d+2A+3B+\sum_{x\in R_2}m_x+2\sum_{j=1}^qm_j.
\end{equation}

For these groups put
$p_\ell=\sum_{x\in G_\ell}\phi_x$ and
$t_\ell=\sum_{x\in T_\ell}\phi_x$, and introduce the finite-dimensional
spaces
\[
 \begin{split}
 U&=\operatorname{span}\bigl(
       \{p_\ell\}_{\ell=1}^{A}\cup\{t_\ell\}_{\ell=1}^{B}
       \cup\{\phi_x:x\in R_2\}\cup\{g_{z_j}\}_{j=1}^{q}\bigr),\\
 V&=U+\operatorname{span}\{\phi_x:x\in\mathcal I\}.
 \end{split}
\]
Distinct exponential functions $\phi_z$ are linearly
independent.  Indeed, after dividing on the positive-measure set
where $\eta\ne0$, a vanishing combination is an exponential
polynomial vanishing on a set with an accumulation point.  Its
analytic continuation is identically zero, and distinct exponential
frequencies then have zero coefficients.  The displayed generators
use disjoint groups of those frequencies, so
\begin{equation}\label{eq:UV-dimensions}
 D_U:=\dim U=A+B+r+q,\qquad D_V:=\dim V=d+A+B+r+q.
\end{equation}
Empty spaces and sums are permitted in the argument.

The antilinear isometry $Jv(u)=\overline{v(-u)}$ fixes $\phi_x$ for
real $x$, as well as $g_z$ and $h_z$.  Inner products between
$J$-fixed vectors are real.  Gram--Schmidt therefore gives a
$J$-fixed orthonormal basis $\psi_1,\ldots,\psi_{D_V}$ of $V$ whose
first $D_U$ vectors span $U$.  The tensors $\psi_k\otimes\psi_k$
are orthonormal.  The real numbers
\[
 \begin{split}
 \alpha_k&=\langle F,\psi_k\otimes\psi_k\rangle\\
 &=\sum_{x\in R_1}\langle\phi_x,\psi_k\rangle^2
  +\sum_{x\in R_2}m_x\langle\phi_x,\psi_k\rangle^2\\
 &\hspace{8mm}+2\sum_{j=1}^qm_j
       \bigl(\langle g_{z_j},\psi_k\rangle^2
                   -\langle h_{z_j},\psi_k\rangle^2\bigr)
 \end{split}
\]
satisfy, by Bessel's inequality, $\mathcal S_f(Z)\ge\sum_k\alpha_k^2$.
Using $\alpha^2\ge4\alpha-4$ for the first $D_U$ terms and
$\alpha^2\ge2\alpha-1$ for the others gives
\begin{equation}\label{eq:weighted-Bessel}
 \mathcal S_f(Z)\ge
 2\sum_{k\le D_U}\alpha_k+2\sum_{k\le D_V}\alpha_k-3D_U-D_V.
\end{equation}

We now bound both partial sums.  Put
\[
 S_0=\sum_{x\in\mathcal I}\|\operatorname{proj}_U\phi_x\|^2,
 \quad
 M_*:=\sum_{x\in R_2}m_x+2\sum_{j=1}^qm_j,
 \quad
 \kappa_0=\min_{|t|\le2c}K_f(t),\quad
 \kappa_1=\min_{|t|\le4c}K_f(t).
\]
A repeated real point contributes exactly its multiplicity in
both spaces.  For a conjugate pair, Parseval for $g_{z_j}\in U$
and Bessel for $h_{z_j}$ show that its contribution in either space
is at least
$2m_j(\|g_{z_j}\|^2-\|h_{z_j}\|^2)=2m_j$.
For a pair, since its sum $p_\ell$ belongs to either space, the
sum of the two squared projection norms is at least
\[
 \tfrac12\|p_\ell\|^2\ge1+\kappa_0.
\]
For a triple the analogous bound is
\[
 \tfrac13\|t_\ell\|^2
 \ge1+\tfrac43\kappa_0+\tfrac23\kappa_1.
\]
The points in $\mathcal I$ contribute $S_0$ in $U$ and exactly $d$
in $V$.  Substitution in \eqref{eq:weighted-Bessel} yields the
complete cluster inequality
\begin{equation}\label{eq:complete-cluster-inequality}
 \begin{split}
 \mathcal S_f(Z)\ge{}&4N-3d-4r-4q
       -4A(2-\kappa_0)\\
 &-4B\bigl(3-\tfrac43\kappa_0-\tfrac23\kappa_1\bigr)+2S_0.
 \end{split}
\end{equation}
This is the algebra behind \cite[(2.28)]{Lamzouri2026}.

For a bound uniform in $f$, use $\cos v\ge1-v^2/2$ and
$|u|\le1/2$ in \eqref{eq:kernel-and-Laplace}:
\begin{equation}\label{eq:uniform-kernel-local}
 K_f(t)\ge1-\frac{\pi^2t^2}{2}.
\end{equation}
Write $e=\pi^2c^2\le1/16$.  Then
$\kappa_0\ge1-2e$ and $\kappa_1\ge1-8e$.
By \eqref{eq:group-cardinalities},
$N\ge d+2A+3B+2(r+q)$.  Thus
\eqref{eq:complete-cluster-inequality} implies
\[
 \mathcal S_f(Z)\ge
 2N-d+2S_0-8eA+(2-32e)B
 \ge2N-d+2S_0-4eN.
\]
The last step uses $2A\le N$ and $2-32e\ge0$.

It remains to estimate $S_0$.  Split $\mathcal I$ into
$\mathcal I_1$, whose points are $c$-isolated from all of $Z$, and
$\mathcal I_2=\mathcal I\setminus\mathcal I_1$.
Every point of $\mathcal I_2$ is within real-part distance $c$ of
a repeated real point or a nonreal conjugate pair; other simple
real points are more than $2c$ away.  Assign it to one such point
or pair.  Since distinct elements of $\mathcal I$ differ by more
than $2c$, at most one point can be assigned to each repeated
real point or each distinct conjugate pair.

If $x\in\mathcal I_2$ is assigned to $v\in R_2$, projection on
$\phi_v\in U$ and \eqref{eq:uniform-kernel-local} give
\[
 \|\operatorname{proj}_U\phi_x\|^2
 \ge K_f(x-v)^2\ge(1-e/2)^2\ge1-e\ge\tfrac12-e.
\]
If it is assigned to $z=v+iy$, then $|x-v|\le c$ and
\[
 \begin{split}
 \langle\phi_x,g_z\rangle
   &=\int_I f(u)\cos(2\pi(x-v)u)\cosh(2\pi yu)\,du\\
   &\ge(1-e/2)M_f(y),\qquad
 \|g_z\|^2=\frac{1+M_f(2y)}2.
 \end{split}
\]
Cauchy--Schwarz applied to $\phi_v$ and $g_z$ shows that
$R(y):=2M_f(y)^2/(1+M_f(2y))\le1$.  Hence
\[
 \begin{split}
 \|\operatorname{proj}_U\phi_x\|^2
 &\ge(1-e/2)^2R(y)\ge R(y)-e\\
 &=\frac{1-H_f(y)}2-e
 \ge\frac{1-[H_f(y)]_+}2-e.
 \end{split}
\]
Summing these bounds and using the injectivity of the assignment,
\begin{equation}\label{eq:uniform-projection-deficit}
 S_0\ge\frac{|\mathcal I_2|}{2}
      -\frac12\sum_{j=1}^q[H_f(\Im z_j)]_+-eN.
\end{equation}
Consequently
\[
 \mathcal S_f(Z)\ge2N-|\mathcal I_1|
       -\sum_{j=1}^q[H_f(\Im z_j)]_+-6eN.
\]
Since $\operatorname{Iso}_c(Z)\ge|\mathcal I_1|$, this proves
\eqref{eq:uniform-finite-isolation}.  The two error contributions
are $4eN$ from the cluster estimate and $2eN$ from
\eqref{eq:uniform-projection-deficit}.
\end{proof}

\section{Unweighted complex pair correlation and transfer to zeros}
\label{sec:pair-transfer}

To apply the finite inequality to zeta zeros, we need its unweighted
pair energy.  The available complex pair-correlation theorem contains
a rational weight; the two fixed tests below remove it by an exact
identity.

For a real, even, integrable function $q$ supported on $[-1,1]$, use
$\widehat q(z)=\int_{-1}^1q(u)e^{-2\pi iuz}\,du$, with its entire
extension.  The unconditional input we need is
\cite[Lemma~5, (3.3)--(3.4)]{BGSTB2024}: if $q$ is Lipschitz at
zero, then, with $L=\log X$,
\begin{equation}\label{eq:BGSTB-input}
 \begin{split}
 &\sum_{\substack{\rho,\rho'\\0<\gamma,\gamma'\le X}}
 \widehat q\!\left(\frac{i(\rho-\rho')L}{2\pi}\right)
       \frac4{4-(\rho-\rho')^2}\\
 &\hspace{12mm}=
 \frac{XL}{2\pi}
 \left(q(0)+2\int_0^1u q(u)\,du+O_q(L^{-1/2})\right).
 \end{split}
\end{equation}
The sum contains every nontrivial zero in the indicated range,
with multiplicity.  In particular, the arguments of $\widehat q$
are allowed to be complex.  No assertion that the zeros are on
the critical line is used.

For an even probability density $f\in L^2(I)$ define
\begin{equation}\label{eq:pair-cost-functional}
 C(f)=\int_I f(u)^2\,du
      +\int_I\int_I |u-v|f(u)f(v)\,du\,dv.
\end{equation}
The next lemma evaluates the unweighted energy in terms of $C(f)$.

\begin{lemma}[Removing the pair weight exactly]\label{lem:unweighted-pair-correlation}
Let $f=\eta^2$, where $\eta$ is real, even and belongs to
$C_c^\infty((-1/2,1/2))$, with $\int_I\eta^2=1$.  Then
\begin{equation}\label{eq:unweighted-pair-energy}
 \frac1{N(X)}
 \sum_{\substack{\rho,\rho'\\0<\gamma,\gamma'\le X}}
 K_f\!\left(\frac{i(\rho-\rho')\log X}{2\pi}\right)^2
 =C(f)+o_f(1).
\end{equation}
\end{lemma}

\begin{proof}
Set $Q=f*f$.  Both $Q$ and $Q''$ are fixed, real, even, smooth
functions compactly supported in $(-1,1)$, so each separately
satisfies the hypotheses of \eqref{eq:BGSTB-input}.  Integration
by parts gives, for every complex $z$,
\[
 \widehat Q(z)=K_f(z)^2,
 \qquad \widehat{Q''}(z)=-4\pi^2z^2K_f(z)^2.
\]
Writing $\Delta=\rho-\rho'$ and $z=i\Delta L/(2\pi)$, we obtain
the exact identity
\begin{equation}\label{eq:weight-removal-identity}
 \left(\widehat Q(z)-\frac{\widehat{Q''}(z)}{4L^2}\right)
 \frac4{4-\Delta^2}=K_f(z)^2.
\end{equation}
There is no pole on these zero differences, since
$|\Re\Delta|<1$.  Apply \eqref{eq:BGSTB-input} to the two fixed
tests $Q$ and $Q''$, and only afterwards take the linear
combination in \eqref{eq:weight-removal-identity}.  The second
main term is $O_f(L^{-2})$ after division by $XL/(2\pi)$, and
the remaining error is $o_f(1)$.  The first main term is
\[
 Q(0)+2\int_0^1uQ(u)\,du
 =\int_I f(u)^2\,du+\int_I\int_I|u-v|f(u)f(v)\,du\,dv=C(f),
\]
where evenness changes $|u+v|$ to $|u-v|$ in the convolution
integral.  Finally, $N(X)\sim XL/(2\pi)$ proves the lemma.
\end{proof}

The pair formula now supplies the energy term in the finite inequality.
The remaining input is a positive-part first moment of horizontal
displacement.  The following proposition states the exact majorant
and moment assumptions needed for the transfer.

\begin{proposition}[Isolation transfer]\label{prop:isolation-transfer}
Fix $a>0$, $\ell>0$, $D\ge0$, and a density $f$ as in
Lemma~\ref{lem:unweighted-pair-correlation}.  Suppose that
\begin{equation}\label{eq:transfer-majorant}
 [H_f(y)]_+\le\ell(y-a)_+\qquad(y\ge0)
\end{equation}
and that the zeros, with their actual multiplicities, satisfy
\begin{equation}\label{eq:transfer-hinge}
 \limsup_{X\to\infty}\frac1{N(X)}
 \sum_{\substack{\rho=\beta+i\gamma\\\beta>1/2,\ 0<\gamma\le X}}
 \left(\frac{(\beta-1/2)\log X}{2\pi}-a\right)_+\le D.
\end{equation}
Then, for every fixed $0<c\le1/(4\pi)$,
\begin{equation}\label{eq:isolation-transfer-bound}
 \liminf_{X\to\infty}\frac{B_0(X,c)}{N(X)}
 \ge2-C(f)-\ell D-6\pi^2c^2.
\end{equation}
\end{proposition}

\begin{proof}
For $X>1$ form the multiset
\begin{equation}\label{eq:global-zero-multiset}
 Z_X=\left\{-\frac{i(\rho-1/2)\log X}{2\pi}:
                     0<\Im\rho\le X\right\}.
\end{equation}
Its cardinality is $N(X)$ and it is conjugation invariant by the
functional equation and conjugation symmetry of $\zeta$:
$\rho\mapsto1-\overline\rho$ preserves multiplicities.  The real
part of its point corresponding to $\rho$ is
$\gamma\log X/(2\pi)$, and the absolute imaginary part is
$|\beta-1/2|\log X/(2\pi)$.  This uses one global $\log X$ for
all zeros below $X$.

Apply Proposition~\ref{prop:finite-isolation} to $Z_X$.  Since
$K_f$ is even, its energy is the sum in
\eqref{eq:unweighted-pair-energy}.  Since $H_f$ is even, each
distinct nonreal conjugate pair is represented by a distinct
right-half-plane zero $\beta>1/2$.  The penalty in
\eqref{eq:uniform-finite-isolation} can therefore be enlarged to
\[
 \sum_{\substack{\rho=\beta+i\gamma\\\beta>1/2,\ 0<\gamma\le X}}
 \left[H_f\!\left(\frac{(\beta-1/2)\log X}{2\pi}\right)\right]_+,
\]
now with multiplicity.  Each representative is inserted once per
its original multiplicity; there is no extra factor of two.
By \eqref{eq:transfer-majorant} and \eqref{eq:transfer-hinge}, the
limsup of this penalty divided by $N(X)$ is at most $\ell D$.

We finally compare the finite multiset with the full ordered array.  A finite-multiset isolated point has
distance greater than $c$ from every other real part, equivalently
both available neighboring ordinate gaps exceed $2\pi c/\log X$.
Only the final point in the truncation can acquire a new neighbor
above $X$, and the convention $n\ge2$ in the definition of $B_0$
can exclude at most the first point.  Repeated ordinates do not
create further exceptions, because they cannot be isolated even
in $Z_X$.  Thus
\begin{equation}\label{eq:endpoint-isolation-comparison}
 B_0(X,c)\ge\operatorname{Iso}_c(Z_X)-2.
\end{equation}
Divide \eqref{eq:uniform-finite-isolation} by $N(X)$, use
Lemma~\ref{lem:unweighted-pair-correlation}, and take a liminf.
The constant in \eqref{eq:endpoint-isolation-comparison} vanishes,
proving \eqref{eq:isolation-transfer-bound}.
\end{proof}
\section{The fixed numerical certificate and admissible smoothing}
\label{sec:certificate}

Two numerical statements remain: the value of the final lower bound
and the majorant required by Proposition~\ref{prop:isolation-transfer}.
Both use only the polynomial and parameter tuple in
\eqref{eq:fixed-parameters}--\eqref{eq:P-definition}; no optimization
enters the proof.  After deriving the elementary formulas, we verify
the majorant on a finite covering of $[0,3]$ and estimate the tail
analytically.  The strict margins then permit an admissible smoothing
with the same slope and threshold.

\subsection{The transform and energy of the limiting density}

Put $I=[-1/2,1/2]$.  For an even nonnegative density $f$ supported on $I$
with $\int_I f=1$, use the notation
\begin{align*}
 M_f(y)&=\int_I f(x)\cosh(2\pi yx)\,dx=K_f(iy),\\
 H_f(y)&=1-\frac{4M_f(y)^2}{1+M_f(2y)},\\
 C(f)&=\int_I f(x)^2\,dx+
       \int_I\int_I |x-z|f(x)f(z)\,dx\,dz.
\end{align*}
These are the transform, projection deficit, and pair-energy constant
used in the preceding section.  In particular, $M_f(y)\ge1$ for real
$y$, so every displayed denominator is positive.  Write $M_0=M_{f_0}$
and $H_0=H_{f_0}$ for the density \eqref{eq:MT-density}, which is the
Montgomery--Taylor density used in \cite[\S3]{Lamzouri2026}.

\begin{lemma}\label{lem:MT-closed-form}
For real $y$,
\begin{equation}\label{eq:M-closed-form}
 M_0(y)=\frac{\cosh(\pi y)+
        \sqrt2\,\pi y\cot(1/\sqrt2)\sinh(\pi y)}
       {1+2\pi^2y^2}.
\end{equation}
Furthermore,
\begin{equation}\label{eq:C-closed-form}
 C(f_0)=C_{\mathrm{MT}}
       =\frac12+\frac1{\sqrt2}\cot(1/\sqrt2).
\end{equation}
\end{lemma}

\begin{proof}
The density is positive on $I$, even, and has integral one.  Set
$b=\sqrt2$ and $t=2\pi y$.  The elementary antiderivative
\[
 \int e^{tx}\cos(bx)\,dx
   =\frac{e^{tx}\bigl(t\cos(bx)+b\sin(bx)\bigr)}{t^2+b^2}
\]
gives
\[
 \int_{-1/2}^{1/2} e^{tx}\cos(bx)\,dx
 =\frac{2\bigl(t\sinh(t/2)\cos(b/2)
           +b\cosh(t/2)\sin(b/2)\bigr)}{t^2+b^2}.
\]
Division by $b\sin(b/2)$ gives \eqref{eq:M-closed-form}.  The formula
has no singularity at the origin, and $M_0(0)=1$.

For the second identity, define, on $I$,
\[
 G(x)=f_0(x)+\int_I |x-z|f_0(z)\,dz.
\]
In the interior of $I$ one has $f_0''=-2f_0$ and
$\frac{d^2}{dx^2}\int_I|x-z|f_0(z)\,dz=2f_0(x)$.
Consequently $G''=0$.  Since $G$ is even, it is constant.  At the
right endpoint, the unit mass and vanishing first moment of $f_0$ give
\[
 G(1/2)=f_0(1/2)+\int_I(1/2-z)f_0(z)\,dz
       =\frac1{\sqrt2}\cot(1/\sqrt2)+\frac12.
\]
Multiplying the constant identity for $G$ by $f_0$ and integrating
proves \eqref{eq:C-closed-form}.
\end{proof}

\subsection{Exact polynomial inputs and the endpoint value}

Every coefficient of $P$ in \eqref{eq:P-definition} is rational.
If
\[
 A=\int_0^1 P'(u)^2\,du,\qquad
 B=\int_0^1 P(u)^2\,du,
\]
exact rational integration gives
\begin{align}
 A&=\frac{783057543745087674299266657684417689707279}
          {419065195577219886170363240902124615327379},
          \label{eq:exact-A}\\
 B&=\frac{1292604115095627224586630676414215319251379}
          {9638499498276057381918354540748866152529717}.
          \label{eq:exact-B}
\end{align}
These fractions require only rational arithmetic: if $P(u)=\sum_{j=0}^{11}p_ju^j$, use
\[
 A=\sum_{j,k=1}^{11}\frac{jk\,p_jp_k}{j+k-1},\qquad
 B=\sum_{j,k=0}^{11}\frac{p_jp_k}{j+k+1}.
\]
The identity
$\int_0^1 PP'=(P(1)^2-P(0)^2)/2=1/2$ then yields, with
$k=\theta r=147\pi/125$,
\begin{equation}\label{eq:exact-square-expansion}
 J:=\int_0^1(P'-\theta rP)^2=A-k+k^2B.
\end{equation}
In particular, the mixed term in this expression has coefficient
$-k$, not $-2k$.  Substitution of \eqref{eq:exact-square-expansion}
into \eqref{eq:moment-cost} gives the exact elementary expression
that is evaluated by interval arithmetic.

The following intervals are deliberately wider decimal enclosures of
the interval outputs.  They summarize the fixed-input evaluation;
the complete output endpoints are supplied in the accompanying
certificate package.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Lower endpoint & Upper endpoint\\
\midrule
$J$ & $0.00457191765729882042$ & $0.00457191765729882043$\\
$m_P(r,\theta)$ & $1.00061874412331700995$ & $1.00061874412331700996$\\
$D_P(a,\theta)$ & $0.00004922286625777224966$ & $0.00004922286625777224967$\\
$C_{\mathrm{MT}}$ & $1.32749929632058835426$ & $1.32749929632058835427$\\
\bottomrule
\end{tabular}
\end{center}
The separately evaluated final expressions satisfy
\begin{align}
 0.67246806891908274
 &<2-C_{\mathrm{MT}}-\ell D_P(a,\theta)
 <0.67246806891908275,
 \label{eq:zero-gap-certificate}\\
 0.67246806299732010
 &<2-C_{\mathrm{MT}}-\ell D_P(a,\theta)-6\pi^2\,10^{-10}
 <0.67246806299732011.
 \label{eq:fixed-gap-certificate}
\end{align}
Thus the loss at $c=10^{-5}$ is paid before rounding the asserted
proportion down to $0.672468$.  The remaining margin is greater than
$6.2997\times10^{-8}$.

\subsection{A finite certificate for the deficit majorant}

\begin{proposition}\label{prop:interval-certificate}
For the density $f_0$ and constants $a=6/5$, $\ell=663/1000$,
\begin{equation}\label{eq:MT-ramp}
 (H_0(y))_+\le \ell(y-a)_+\qquad(y\ge0).
\end{equation}
There is strict separation from the relevant comparison functions
on each of the compact ranges $[0,1.22]$ and $[1.22,3]$.
\end{proposition}

\begin{proof}
For $i=0,\ldots,29999$, let
\[
 I_i=\left[\frac{i}{10000},\frac{i+1}{10000}\right].
\]
Using \eqref{eq:M-closed-form} and
$H_0(y)=1-4M_0(y)^2/(1+M_0(2y))$, the accompanying interval program
verifies the following exhaustive list of comparisons at 55 decimal
digits of interval precision:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Index range & Covered range & Verified comparison\\
\midrule
$0\le i\le12199$ & $[0,1.22]$ & $\sup H_0(I_i)<0$\\
$12200\le i\le29999$ & $[1.22,3]$ &
$\sup H_0(I_i)<\inf\ell(I_i-a)$\\
\bottomrule
\end{tabular}
\end{center}
Here $H_0(I_i)$ denotes an interval enclosure of the complete image
of the cell, not a set of sampled point values.  Endpoints are formed
from exact terminating decimal strings, so neighboring cells have
identical boundary values.  The two ranges contain $12{,}200$ and
$17{,}800$ cells, respectively, and their union is $[0,3]$.

The first range contains $[0,a]$ and extends beyond $a$.  On it,
$(H_0)_+=0$, so \eqref{eq:MT-ramp} follows.  On the second range,
$y>a$ and the second set of comparisons implies the same inequality.
For $y\ge3$, positivity of the denominator gives $H_0(y)\le1$, whereas
\[
 \ell(y-a)\ge\ell(3-a)=\frac{5967}{5000}=1.1934>1.
\]
This proves the analytic tail without numerical evaluation there.
Finally, each comparison in the finite list is strict.  The minimum
of its finitely many positive separations is positive, which gives
the stated compact separation.
\end{proof}

\begin{remark}[Implementation and reproducibility]
The numerical part of Proposition~\ref{prop:interval-certificate}
is a computer-assisted finite inequality verification.  Its role is
limited to the specified elementary functions and fixed cells.
The certificate includes the actual source, exact inputs, complete
inherited logs, and a separate exact rational check of
\eqref{eq:exact-A}--\eqref{eq:exact-square-expansion}.

The endpoint comparisons can be checked directly in the supplied code.
The first loop
tests the sign of the upper interval endpoint after conversion to a
Python floating-point number.  A finite nonnegative endpoint cannot
round to a strictly negative number, so the strict negative test is
valid; negative underflow to signed zero would fail the test.  The
second loop compares interval endpoints directly.  Floating-point
extrema printed for diagnostic purposes are not used as outward
rounded bounds or as the quantitative separation in the smoothing
proof.

The numerical certificate and its archived replay accompany the
source as unchanged companion packages.  Each contains a README with
the code, exact inputs, and commands needed to reproduce its checks.
The replay uses byte-identical interval source; its rational
polynomial check is a separate calculation.

Earlier manuscript preparation also included a bounded fixed-input
check of the rational identities, the transform antiderivative, and
the final intervals.  This editorial revision inherits those checks
and the cell certificate; it does not rerun the complete cell scan.
The original logs record precision and successful assertions but
omit the original Python, operating-system, and package versions.
The later replay and bounded-check environments are recorded
separately.  Verification therefore relies on the supplied code and
interval implementation, without a formal proof-assistant check.
\end{remark}

\subsection{Smoothing while preserving the majorant}

The pair-correlation lemma requires the square of a smooth function
supported in the interior of $I$, whereas $f_0$ is positive at the
endpoints.  We use the strict inequalities in
Proposition~\ref{prop:interval-certificate} to approximate $f_0$
within that class while preserving the majorant and its slope $\ell$.

\begin{lemma}\label{lem:smooth-ramp}
There are even real functions
$\eta_\varepsilon\in C_c^\infty((-1/2,1/2))$, with
$f_\varepsilon=\eta_\varepsilon^2$ and $\int_I f_\varepsilon=1$,
such that
\begin{equation}\label{eq:smooth-C-convergence}
 \|f_\varepsilon-f_0\|_1+\|f_\varepsilon-f_0\|_2\longrightarrow0,
 \qquad C(f_\varepsilon)\longrightarrow C_{\mathrm{MT}}.
\end{equation}
For every sufficiently small fixed $\varepsilon>0$, the same
majorant holds for all $y\ge0$:
\begin{equation}\label{eq:smooth-ramp}
 (H_{f_\varepsilon}(y))_+\le\ell(y-a)_+.
\end{equation}
\end{lemma}

\begin{proof}
Choose even smooth cutoffs $\chi_\varepsilon$ compactly supported in
$(-1/2,1/2)$, with $0\le\chi_\varepsilon\le1$, converging pointwise
to $1$ at every interior point.  Put
\[
 Z_\varepsilon=\int_I\chi_\varepsilon(x)^2f_0(x)\,dx,
 \qquad
 \eta_\varepsilon(x)=
 \frac{\chi_\varepsilon(x)\sqrt{f_0(x)}}{\sqrt{Z_\varepsilon}},
 \qquad f_\varepsilon=\eta_\varepsilon^2.
\]
The cosine formula defining $f_0$ on $I$ extends to a smooth,
strictly positive function on a neighborhood of $I$.  Since the cutoffs
vanish near the endpoints, the functions above have all the asserted
smoothness and symmetry properties after extension by zero.  Dominated convergence gives $Z_\varepsilon\to1$ and
convergence of $f_\varepsilon$ to $f_0$ in both $L^1(I)$ and $L^2(I)$.
For nonnegative unit-mass densities on $I$, the bound $|x-z|\le1$
gives
\begin{align*}
 |C(f_\varepsilon)-C(f_0)|
 &\le (\|f_\varepsilon\|_2+\|f_0\|_2)
        \|f_\varepsilon-f_0\|_2
       +2\|f_\varepsilon-f_0\|_1.
\end{align*}
This proves the second convergence in
\eqref{eq:smooth-C-convergence}.

For any fixed $R>0$, evenness and the integral definition imply
\[
 \sup_{|y|\le R}|M_{f_\varepsilon}(y)-M_0(y)|
 \le\cosh(\pi R)\|f_\varepsilon-f_0\|_1\longrightarrow0.
\]
Because $M_{f_\varepsilon}(y)\ge1$ and $M_0(y)\ge1$, the
rational expression defining $H_f$ has a denominator bounded below
by $2$.  Taking $R=6$ therefore gives uniform convergence
$H_{f_\varepsilon}\to H_0$ on $[0,3]$.

Let $\delta>0$ be less than the minimum compact separation in
Proposition~\ref{prop:interval-certificate}.  For sufficiently small
$\varepsilon$, uniform convergence makes
$\sup_{0\le y\le3}|H_{f_\varepsilon}(y)-H_0(y)|<\delta$.
The inequalities $H_{f_\varepsilon}<0$ on $[0,1.22]$ and
$H_{f_\varepsilon}<\ell(y-a)$ on $[1.22,3]$ follow.  The analytic
tail is unchanged, since every nonnegative unit-mass density has
$H_f\le1$ and $\ell(3-a)>1$.  This proves \eqref{eq:smooth-ramp}.
\end{proof}

The preceding lemma permits a fixed admissible smoothing to approach
the displayed energy constant arbitrarily closely while preserving
the entire deficit majorant.  The gap-loss estimate in the preceding
section is uniform over this family and has coefficient $6\pi^2$.
In applying the asymptotic formula, each $\varepsilon$ is fixed before
$X\to\infty$.  One may then let $\varepsilon\to0$ in the resulting
inequality for the liminf.  No height-dependent smoothing and no
uniformity in the test-function-dependent asymptotic remainder are
required.  These orders of limits are used explicitly in the final
proof below.
\section{Completion of the proof and scope}\label{sec:completion}

The uniform gap estimate lets us fix $c$ before choosing the test
function.  We first combine the preceding results in that order to
prove the explicit theorem, then explain the weaker existence
statement available from a test-dependent gap error.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First fix $0<c\le1/(4\pi)$.  Choose an even cutoff
$\chi_\varepsilon\in C_c^\infty((-1/2,1/2))$ with
$0\le\chi_\varepsilon\le1$ and $\chi_\varepsilon\to1$ in the interior,
and put
\[
 f_\varepsilon=
 \frac{\chi_\varepsilon^2f_0}
      {\int_{-1/2}^{1/2}\chi_\varepsilon^2f_0}.
\]
For every sufficiently small fixed $\varepsilon>0$, the certified
strict margins and the smoothing argument give
\[
 [H_{f_\varepsilon}(y)]_+\le\ell(y-a)_+
 \qquad (y\ge0).
\]
The analytic estimates are now applied with this function fixed.
Proposition~\ref{prop:truncated-moment}, together with the
finite-multiset transfer and the pair-energy formula, yields
\begin{equation}\label{eq:smoothed-final}
 \liminf_{X\to\infty}\frac{B_0(X,c)}{N(X)}
 \ge 2-C(f_\varepsilon)-\ell D_P(a,\theta)-6\pi^2c^2.
\end{equation}
The gap term is uniform in $\varepsilon$.
The terms denoted $o_{f_\varepsilon}(1)$ have already vanished in the
height limit.  No uniform rate for those terms is used.

The left side of \eqref{eq:smoothed-final} is independent of
$\varepsilon$.  Letting $\varepsilon\to0$ afterwards, and using
$C(f_\varepsilon)\to C_{\mathrm{MT}}$, proves
\eqref{eq:quantitative-bound} throughout its stated range.
Now suppose $c\le10^{-5}$.  The directed interval evaluation supplies
\[
 2-C_{\mathrm{MT}}-\ell D_P(a,\theta)>0.6724680689.
\]
Since $\pi^2<10$,
\[
 6\pi^2c^2\le6\pi^2\,10^{-10}<6\cdot10^{-9}.
\]
Consequently the lower bound is greater than $0.6724680629$ and hence
greater than $0.672468$.  The more precise certified evaluation at
$c=10^{-5}$ is greater than $0.67246806299$.
This proves the theorem.  Equivalently, it suffices to prove the endpoint
$c=10^{-5}$ and use that $B_0(X,c)$ is nonincreasing in $c$.
\end{proof}

\begin{remark}[A separate existence statement]\label{rem:existential}
There exists $c_0>0$ such that the same numerical lower bound holds for
every fixed $0<c\le c_0$, even if one uses only the $O_f(c^2)$ remainder
in Lamzouri's original small-gap argument
\cite[Proposition~2.3]{Lamzouri2026}.

Indeed, the certified excess before the gap cost is greater than
$6.89\cdot10^{-8}$.  First choose a fixed $\varepsilon$ for which the
linear majorant remains valid and
$|C(f_\varepsilon)-C_{\mathrm{MT}}|<2\cdot10^{-8}$.
For this fixed function, write the original error bound as
$A_\varepsilon c^2$ on its permitted small-gap range.  Choose $c_0>0$
inside that range so that $A_\varepsilon c_0^2<2\cdot10^{-8}$.
For each fixed $0<c\le c_0$, pass to the height limit.  More than
$2.89\cdot10^{-8}$ of excess over $0.672468$ remains.
This argument establishes existence without identifying $c_0$.
The explicit value $c_0=10^{-5}$ in Theorem~\ref{thm:main} uses the
separate uniform error bound proved above.
\end{remark}

\subsection*{Scope of the result}
The theorem concerns both neighboring gaps in the entire
multiplicity-counted sequence, with off-line zeros retained.
It follows from unconditional analytic inputs and the explicit
inequalities above; no RH, pair-correlation conjecture, or
well-spacing hypothesis is imposed.  Both $c$ and the test function
remain fixed when each height limit is taken.

The numerical certificate verifies the stated elementary inequalities
for one fixed polynomial and kernel.  It is not a computation of zeta
zeros.  The theorem gives an asymptotic lower bound, with neither an
effective finite-height threshold nor a claim of optimality.
\section*{AI-assistance statement}
GPT and Claude assisted with comparisons of ideas, calculations,
source organization, proof checking, and writing during preparation
of the research materials.  Gemini supplied supplementary comments
on numerical and prior-art comparisons.  GPT also assisted with the
English manuscript and this editorial revision.  AI suggestions were
treated as material requiring verification.  These systems are neither
authors nor independent referees; their use does not constitute
independent human review or formal verification of the numerical
software.  The manuscript has not been peer reviewed.

\end{document}